\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\date{{\large Márton Hraboczki}\\[3pt]December 31, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}

\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\rk}{\operatorname{rank}}

\allowdisplaybreaks
\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\dom}{\operatorname{dom}}

\newcommand{\otp}{\operatorname{otp}}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.}
\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\VP}{\mathsf{VP}}
\newcommand{\VF}{\VP_{\mathrm{fin}}}
\newcommand{\Co}{\mathsf{Co}}
\newcommand{\Ch}{\mathsf{Ch}}
\newcommand{\Qc}{\mathsf{Q}}
\newcommand{\Qch}{\mathsf{Q}_{\mathrm{ch}}}
\newcommand{\Ber}{\mathsf{B}}
\newcommand{\LL}{\mathcal L}
\newcommand{\Tag}{\mathcal T}
\newcommand{\K}{\mathcal K}

\newcommand{\Cn}{C^{(n)}}
\newcommand{\crit}{\operatorname{crit}}
\newcommand{\Vop}{Vop\v{e}nka}
\hypersetup{pdftitle={Vopenka's principle and compactness without choice},
 pdfsubject={Makowsky-type characterizations in ZF and the first compactness indices of full second-order logic},
 pdfkeywords={Vopenka's principle, compactness, generalized quantifier, Berkeley cardinal, weak extendibility}}
\newcommand{\proofat}[1]{\hyperref[proof:#1]{\normalfont\small\textit{(proof on p.~\pageref*{proof:#1})}}}
\newcommand{\proofstart}[1]{\par\Needspace{4\baselineskip}\phantomsection\label{proof:#1}}
\newcommand{\mainmark}[2]{\par\Needspace{5\baselineskip}\pdfbookmark[2]{Theorem #1. #2}{statement.#1}\nopagebreak}
\newtheorem*{cor*}{Corollary}
\begin{document}
\title[\Vop's principle and compactness without choice]{\Vop's principle and compactness\\without choice}
\maketitle
\markboth{\Vop's principle and compactness without choice}{\Vop's principle and compactness without choice}

\begin{summarytext}
Makowsky characterized \Vop's principle by compactness for finitely
generated logics. In $\ZF$ we obtain a characterization for each
nonempty set $X$ of quantifier labels. Compactness somewhere for every
uniformly definable $X$-indexed family of generalized quantifiers is
equivalent to \Vop's principle for vocabularies listed by $X$ with
finitely many extra symbols. Chain compactness gives the same scheme.
If the finite and unrestricted schemes differ, the first well-orderable
size of a family for which compactness can fail at every index is the
largest Berkeley cardinal. The separation is also visible in a single
fixed logic. For full finitary second-order logic the least chain
compactness index, when it exists, is the cofinality of the least
ordinary index. The latter exists and is singular exactly when there is
a rank-Berkeley cardinal. In that case the first rank-Berkeley cardinal
lies strictly between the two indices.
\end{summarytext}
\metadata{Primary 03E55. Secondary 03E25, 03C75, 03C80.}
{\Vop's principle, generalized quantifiers, chain compactness, weak
extendibility, rank-Berkeley cardinals.}
\frontcontents

\section{Introduction}

A sentence of first-order logic with generalized quantifiers uses only
finitely many symbols. Why should it matter whether the logic offers
one quantifier or a whole set of them? A compactness argument has to
interpret all the sentences of a theory in the same model. In an
embedding proof the ordinary symbols can be renamed, once and for all,
by the embedding. The meaning of a quantifier must survive the
renaming. Thus even a theory of very short sentences can require many
objects to be fixed simultaneously.

Makowsky's theorem \cite{Mak} suggests asking which form of \Vop's
principle accounts for this requirement. In the absence of choice the
distinction between finite and arbitrary vocabularies has large
cardinal strength, as Mohammd showed \cite[Theorems 5.2 and 5.13]{Moh}.
We give an intermediate principle for each set of labels and show how
to read its exact scope from a family of quantifiers of a single type.
No well-ordering of the label set is assumed.

\subsection{The schemes}

We work in $\ZF$. All indices of compactness are infinite initial
ordinals. Following Duncan, Karagila and Osinski \cite[\S2]{DKO}, call
a set \emph{small at $\lambda$} if there is no surjection from it onto
$\lambda$. For a logic $\LL$ write
\begin{itemize}
\item $\Co_\lambda(\LL)$ if every theory whose subtheories small at
$\lambda$ have models has a model, and
\item $\Ch_\kappa(\LL)$ if the union of every increasing
$\kappa$-sequence of satisfiable theories is satisfiable.
\end{itemize}
The theories in a chain use a common set vocabulary. In either
definition the vocabulary and the theory may be arbitrary sets.
In particular, smallness cannot be tested just by asking which
ordinals inject into a theory.

The scheme $\VP$ asserts that in every definable proper class of
structures of a single set vocabulary there are distinct structures
$A,B$ and an elementary embedding $A\to B$. Throughout, definability
allows set parameters. Write $\VF$ for the restriction to finite
vocabularies. For $X\ne\varnothing$, write $\VP[X]$ for the restriction
to finite vocabularies and to vocabularies whose symbols can be listed,
with repetitions, by $X\sqcup k$ for some finite $k$. The finite part
allows the membership symbol and a few constants in a rank structure.
In $\ZF$ even an infinite $X$ need not absorb an extra symbol.

Let $\Qc[X]$ assert that for every uniformly definable family
$(Q_x:x\in X)$ of generalized quantifiers of finite relational types,
first-order logic with these quantifiers has an ordinary compactness
index. The index may depend on the entire family. Define $\Qch[X]$
using chain compactness.

\mainmark{A}{Quantifier labels and vocabularies}
\begin{main}[\proofat{A}]\label{main:vp}
For each nonempty set $X$ there are equivalences of schemes
\[
             \VP[X]\quad\Longleftrightarrow\quad
             \Qc[X]\quad\Longleftrightarrow\quad\Qch[X].
\]
In each compactness scheme it suffices to consider quantifiers of type
$(2,1)$. The scheme for all one-quantifier extensions characterizes
$\VF$. The scheme for all set-indexed families characterizes full
$\VP$.
\end{main}

For finite vocabularies this gives a direct answer to the compactness
question in the absence of choice.

\begin{cor*}
Over $\ZF$, $\VF$ is equivalent to the assertion that every extension
of first-order logic by finitely many definable generalized quantifiers
of finite relational types has an ordinary compactness index.
\end{cor*}
\begin{proof}
Apply Theorem~\ref{main:vp} to each nonempty finite $X$.
In the reverse direction a singleton suffices.
\end{proof}

Keeping the family of quantifiers finite while allowing arbitrary set
vocabularies in $\VP$ changes the answer. By Corollary~\ref{cor:equicon},
the finite compactness scheme together with the failure of full $\VP$
is equiconsistent over $\ZF$ with a Berkeley cardinal.
Section~\ref{sec:final} compares this formulation with \cite{DKO}.

Each assertion about definable classes is a scheme, with one instance
for each fixed definition and with universal closure over its
parameters. For example, to deduce one instance of $\VP[X]$ we will
choose one integer $n$ from the formula defining the class. A failure
of a scheme below always refers to a particular failed instance. No
satisfaction predicate for the universe is implicit in these statements.

The difference between the two extremes in Theorem~\ref{main:vp} can
already be measured on well-orderable sets of labels. Recall that a
cardinal $\theta$ is \emph{Berkeley} if, whenever $\theta\in M$ and $M$
is transitive, for every $\xi<\theta$ there is an elementary
$i:M\to M$ with $\xi<\crit(i)<\theta$. Here and below a critical
point is the least moved ordinal.

\mainmark{B}{The largest Berkeley cardinal}
\begin{main}[\proofat{B}]\label{main:threshold}
Assume $\VF$ and a failure of $\VP$. There is a largest Berkeley
cardinal $\Theta$. For each nonzero ordinal $\gamma$,
\[
              \Qc[\gamma]\quad\Longleftrightarrow\quad
              \Qch[\gamma]\quad\Longleftrightarrow\quad \gamma<\Theta .
\]
There is a single $\Theta$-indexed family of type $(2,1)$ admitting
neither index. Its nonempty restrictions to fewer than $\Theta$
labels all have a common ordinary compactness index.
\end{main}

The threshold in this theorem is a size of a \emph{family}. It is
natural to ask whether the separation affects the compactness index of
any familiar \emph{fixed logic}. For this we turn to full finitary
second-order logic $\LL^2$.

\subsection{The first two indices of full second-order logic}

A cardinal $\kappa$ is \emph{weakly extendible} if for every $t>\kappa$
there is an elementary $j:V_t\to V_u$, for some $u$, with critical
point $\kappa$. For \emph{extendibility} we require also $j(\kappa)>t$.
A cardinal $\rho$ is \emph{rank-Berkeley} if for all $\xi<\rho<t$
there is an elementary $i:V_t\to V_t$ fixing $\rho$ with
$\xi<\crit(i)<\rho$ \cite[Definition 4.4]{Moh}.

Duncan, Karagila and Osinski \cite[Proposition 4.3 and Question 4.4]{DKO}
analyzed chain compactness and asked about its relation to ordinary
compactness. Li \cite[\S\S1--3]{Li} proved that the existence of either
index for $\LL^2$ implies the existence of the other. We use Li's
first-failure recursion to calculate the cofinality of the first
success. The terms of this recursion below the first success also give
the fixed ordinals needed to locate a rank-Berkeley cardinal.

\mainmark{C}{The two second-order indices}
\begin{main}[\proofat{C}]\label{main:indices}
For $\LL^2$ the existence of either compactness index is equivalent
to the existence of a weakly extendible cardinal. If $\eta$ is the
least ordinary index and $\delta$ the least chain index, then
\[
       \delta=\cf(\eta)=
        \min\{\kappa:\kappa\text{ is weakly extendible}\}.
\]
The two indices exist and differ if and only if a rank-Berkeley
cardinal exists. In this case the least such cardinal $\rho$ satisfies
$\delta<\rho<\eta$.
\end{main}

Every Berkeley cardinal is rank-Berkeley by the parameter lemma
\cite[Lemma 4.2]{Moh}, applied with the cardinal itself as parameter.
Thus under the hypotheses of Theorem~\ref{main:threshold} the first
ordinary index of $\LL^2$ is singular. This is a consequence for a
logic whose syntax does not mention the family witnessing separation.

\step{Plan of the proof}
We first give the transfer from embeddings to models and construct
test quantifiers that reverse it. The two compactness tests differ by
one requirement on an extra constant in an elementary diagram. We then
compute their minima by a common recursion. This proves the equivalence
of schemes and reduces the singular case to a question about fixed
points. We finish by identifying the threshold in
Theorem~\ref{main:threshold} and comparing ordinary compactness with a
diagonal test in which the syntax varies with the index.

\section{Rank embeddings and the transfer of models}\label{sec:transfer}

All structures have nonempty domains. A vocabulary is a set of
symbols with specified kinds and finite arities. Structures are coded
by a domain and an interpretation function, so that taking the
interpretation at a specified symbol commutes with elementary maps.

\begin{defn}\label{def:q}
A quantifier of type $(m_1,\ldots,m_k)$ is an isomorphism-invariant
class of tuples $(D,R_1,\ldots,R_k)$ with $R_i\subseteq D^{m_i}$.
In an application of the quantifier the relations are defined by the
argument formulas, with the remaining free variables assigned values.
An $X$-indexed family is uniformly definable if fixed formulas give the
types and the membership test from $x\in X$, $X$ and a common parameter
$p$. We use finite formula trees with a separate symbol for each
label, even when two interpretations agree.
\end{defn}

Write $\Cn=\{t:V_t\prec_{\Sigma_n} V\}$ for a fixed positive integer
$n$. The reflection theorem gives arbitrarily high such ranks in
$\ZF$. We will use the following two settings. In each, a map is an
elementary embedding $j:V_t\to V_u$ between the indicated ranks.
\begin{enumerate}
\item In the \emph{unrestricted case} let $h=\omega$. All heights above
$h$ are eligible, and all such maps are admissible.
\item In the \emph{case with parameters} fix $n,p,X$ as above. Put
$h=\max\{\omega,\rk(\langle p,X\rangle)\}+\omega$. Eligible heights are
members of $\Cn$ above $h$. An admissible map fixes $p$, $X$ and
each $x\in X$.
\end{enumerate}
In either case $j(h)=h$. In the second case the two requirements on
$X$ serve different purposes. Fixing $X$ preserves the interpretation
rule, and fixing each element preserves the label at each node of a
formula.

\begin{defn}\label{def:jd}
For an ordinal $a$, let $J(a)$ say that for every eligible $t>a$ there
is an admissible $j:V_t\to V_u$ with $j(a)\ge t$. For an infinite
cardinal $\kappa$, let $D(\kappa)$ say that at unboundedly many eligible
$t>\kappa$ there is an admissible $j:V_t\to V_u$ with
$\sup j[\kappa]<j(\kappa)$.
\end{defn}

The assertions depend on the setting. $J(a)$ is upward closed in $a$
because embeddings are increasing on ordinals. If it holds then
$a>h$. For $D(\kappa)$ the critical point can be below the ranks of
the parameters.

\subsection{Restriction and correctness}

Here are details about the uses of ranks in both directions of the
argument. For calculations with set structures we work at heights $s$
that are limits of limit ordinals. For $a<s$ this gives
$a+\omega\cdot 2<s$. It leaves room for the finite sequences on $V_a$,
the hierarchy through $a$, and the satisfaction relations and graphs
used on any fixed finite list of structures in $V_a$. The condition
that limit ordinals are unbounded is first-order and passes to the
target. Every member of $\Cn$ has this closure, by $\Sigma_1$
reflection of ordinal recursions.

If $s\in\Cn$ and $v<s$, then
\begin{equation}\label{eq:truth}
              V_v\prec_{\Sigma_n}V_s \quad\Longleftrightarrow\quad
              v\in\Cn .
\end{equation}
Indeed, compare each formula on parameters from $V_v$ with its truth
in $V$. The left side is computed in $V_s$ by set satisfaction for
$V_v$ and partial truth at the fixed complexity $n$ in $V_s$.
The partial truth definition uses bounded truth on sets and the fixed
number of unbounded quantifier blocks. In particular it does not
require $V_s$ to satisfy all of Replacement.

Suppose $j:V_s\to V_z$ is admissible between such high ranks and
$t<s$ is eligible. Then
\[
                    j\res V_t:V_t\longrightarrow V_{j(t)}
\]
is elementary by relativization, and in the case with parameters
\eqref{eq:truth} at both ends makes $j(t)$ eligible. In the
unrestricted case one can restrict a map from any sufficiently higher
rank to an intermediate height with this closure. For instance, take
the source above $t+\omega\cdot 2$. The hierarchy through $t$ exists
there, and its image is the genuine hierarchy through $j(t)$ by
fullness of the ranks. This observation lets us require the closure
whenever witnesses occur at unbounded heights. It also shows that
replacing $j(a)\ge t$ by $j(a)>t$ in $J(a)$ is harmless.

\begin{lem}[Large images from reflection]\label{lem:jump}
Assume $\VP[X]$. For any $n,p$ in the case with parameters there is
an infinite cardinal $\lambda$ satisfying $J(\lambda)$.
\end{lem}
\begin{proof}
We use the closure argument of Goldberg \cite[Lemma 2.4]{Gol}, keeping
the constants that specify the family. If the conclusion fails,
upward closure and Hartogs' theorem give, for every $a\ge h$, a
least eligible $F(a)>a$ at which there is no required map.

There are arbitrarily large limit $b>h$ such that $F(a)<b$ whenever
$h\le a<b$. Starting above any given bound, repeatedly pass from $c$
to an ordinal strictly above $c$ and all $F(a)$ for $h\le a\le c$.
The supremum of the first $\omega$ steps works. Form the proper class
of structures
\[
                 (V_{F(b)},\in,b,p,X,(x)_{x\in X})
\]
at these closure points. Its vocabulary is permitted by $\VP[X]$.
An embedding between distinct members sends $b$ to a different
$b'$, since $b$ determines the entire member. Ordinals cannot
decrease, so $b<b'$. Closure at $b'$ gives $F(b)<b'=j(b)$, and
the named constants make the map admissible. This contradicts the
choice of $F(b)$.
\end{proof}

\subsection{A model for the image of the theory}

For a set $S$, write $\aleph^*(S)$ for the least positive ordinal
onto which $S$ does not surject. It exists since a surjection onto
an ordinal gives an injection of that ordinal into $\mathcal P(S)$
by its fibers. The distinction between $j[T]$ and $j(T)$ is the
reason for using this notion of size.

\begin{lem}[Transfer]\label{lem:transfer}
For $\LL^2$ in the unrestricted case, and for a uniformly definable
family as in Definition~\ref{def:q} in the case with parameters and
$n$ sufficiently large, we have
\[
                 J(\lambda)\ \Longrightarrow\ \Co_\lambda(\LL),
          \qquad D(\kappa)\ \Longrightarrow\ \Ch_\kappa(\LL).
\]
In the second case it suffices that the family, its types and
satisfaction be absolute at the eligible ranks.
\end{lem}
\begin{proof}
In a full limit rank containing the domain, all its finite-arity
relations are present. This gives absoluteness of second-order
satisfaction by induction on formulas. For a fixed definable family
take $n$ high enough to reflect the relevant formulas, including the
satisfaction test. In either case all subtheories of a theory in the
rank are present. Surjections between two given sets in the rank are
computed correctly, since their graphs also belong to it.

Suppose first that every subtheory of $T$ small at $\lambda$ has a
model. By Replacement the least ranks of models of these subtheories
form a set. Choose an eligible source height $t$ as in the preceding
subsection above these ranks, the vocabulary, the data of the problem
and $\aleph^*(T)$. The local assertion holds in $V_t$. This argument
chooses no family of models.

Apply $J(\lambda)$. By elementarity, $V_u$ satisfies the local
assertion about $j(T)$ and $j(\lambda)$. The set $j[T]$ is a subset
of $j(T)$, hence belongs to $V_u$. If it mapped onto $j(\lambda)$,
then $T$ would map onto $\aleph^*(T)$, by the bijection with $j[T]$
and truncation of the range, since
$j(\lambda)\ge t>\aleph^*(T)$. Thus $V_u$ supplies a model $B$ of
$j[T]$ and satisfaction is absolute.

For an increasing chain $\vec T=(T_i:i<\kappa)$ choose the height
above the least ranks of models of its stages. By $D(\kappa)$ we can
arrange $\beta=\sup j[\kappa]<j(\kappa)$. For $T=\bigcup_{i<\kappa}T_i$
we have
\[
               j[T]\subseteq \bigcup_{i<\kappa}j(T_i)
                      \subseteq j(\vec T)_\beta .
\]
A model of this last stage again supplies $B$.

Finally interpret each old symbol $r$ on the domain of $B$ by
$j(r)^B$. An induction on each finite formula identifies truth in the
resulting structure with truth of its image in $B$. The ordinary
symbols are treated by construction, second-order variables range over
the same relations, and each quantifier label and the parameters
giving its meaning are fixed. This yields a model of $T$.
\end{proof}

\section{Recognizing the target of an elementary diagram}\label{sec:tests}

To reverse the transfer, we want any model of the diagram to give a
map into a full rank. For $\LL^2$ this is Magidor's observation
\cite{Mag}, in the form of \cite[Fact 2.2]{DKO}. We recall why the
full semantics matters. Require the membership relation to be
extensional and well founded, using a unary second-order variable for
arbitrary nonempty subsets. Require also that every subset of the
predecessors of an element be represented by an element. In the
transitive collapse this says that for each $x$ in the collapse every
subset of $x$ belongs to the collapse. Finally require that there be
ordinals, that the ordinals have no last member, that the cumulative
hierarchy exists through each ordinal, and that each set belong to
some level. These last clauses are first order, with the hierarchy
coded by functions. Induction on the ordinals of the collapse
identifies its hierarchy with the genuine one, since power sets are
computed correctly. Thus the collapse is some $V_u$ of limit height.
All sufficiently high limit ranks satisfy this sentence, denoted
by $\Phi$.

With labels we need to recognize a correct rank and preserve specified
objects in it. The price of doing so is a unary predicate in addition
to the membership relation.

\begin{defn}[The test family]\label{def:tag}
Fix $n,p,X$ as in Section~\ref{sec:transfer}. Put
$a_x=\langle p,X,x\rangle$ for $x\in X$. Write $\Tag(n,p,X)$ for
first-order logic with the family of type $(2,1)$ given by
\[
 Q_x(D,E,P)\quad\Longleftrightarrow\quad
 \exists v\in\Cn\
    \bigl(a_x\in V_v\ \land\ (D,E,P)\cong(V_v,\in,\{a_x\})\bigr).
\]
\end{defn}

\begin{lem}\label{lem:truth}
Satisfaction for $\Tag(n,p,X)$ is absolute at the eligible heights
for this very $n$.
\end{lem}
\begin{proof}
Let $D,E,P$ belong to $V_s$ at an eligible height. The existence of
a transitive set and an isomorphism taking $(D,E)$ onto that set
with membership is $\Sigma_1$. Thus if the collapse exists it is
available in $V_s$, and any collapse found there is genuine.
Uniqueness leaves only the test that the transitive set be a rank,
the comparison \eqref{eq:truth}, and the image of the singleton.
All are computed correctly in $V_s$. The relations defined by argument
formulas belong to $V_s$ as subsets of finite powers of $D$, so
induction on formulas proves the claim.
\end{proof}

Increasing $n$ to verify this lemma would change the logic under
consideration. This is why the collapse calculation is needed even
though the general transfer lemma allows us to choose $n$ freely.

\begin{thm}[Exact tests at a given index]\label{thm:tests}
Use the unrestricted case for $\LL^2$ and the case with parameters
$n,p,X$ for $\Tag(n,p,X)$. In each case
\[
            \Co_\lambda(\LL)\ \Longleftrightarrow\ J(\lambda),
       \qquad
            \Ch_\kappa(\LL)\ \Longleftrightarrow\ D(\kappa).
\]
\end{thm}
\begin{proof}
The implications from right to left are Lemmas~\ref{lem:transfer}
and~\ref{lem:truth}. For the other directions we give the diagram
argument of Li \cite[\S1]{Li} together with its version for the test
family.

\step{The common part of the diagram}
At a sufficiently large eligible height $s$ that is a limit of limit
ordinals take the first-order elementary diagram of $(V_s,\in)$ with
relation symbol $E$ and constants $c_z$ for all $z\in V_s$. Add a
fresh constant $d$. In the unrestricted case include $\Phi$. In the
other case include the sentences
\[
       Q_x\bigl((v,w)\mapsto v\,E\,w,\ z\mapsto z=c_{a_x}\bigr)
                                               \qquad (x\in X).
\]
Here the arrows specify the variables bound in the argument formulas.
Since $X$ is nonempty at least one test is imposed. All tests use
the same $E$. By uniqueness of the collapse their isomorphisms have
one target and agree on every element. For example, with the
two labels $0,1$, two separate isomorphisms cannot interchange the
points coding $\langle p,X,0\rangle$ and $\langle p,X,1\rangle$.
Their composition would give a nonidentity isomorphism between
transitive membership structures. Writing $\pi$ for the collapse of the membership
reduct of a model $B$, the elementary diagram gives an embedding
\[
            j:V_s\to V_u,\qquad j(z)=\pi(c_z^{\,B}).
\] In the second case $u\in\Cn$ and $j(a_x)=a_x$ for
every $x$, so $j$ is admissible. In particular $u\ge s$, since
$j$ is increasing on ordinals.

\step{Forcing a large value}
Fix an eligible $t>\lambda$, an initial ordinal $\chi>t$, and take
$s$ sufficiently far above $\chi$. Add the requirements
\begin{equation}\label{eq:requests}
  c_i\,E\,d\quad(i<\chi),\qquad
  \exists\zeta\,E\,c_\lambda\ \exists f\
             (f\text{ is an injection from }d\text{ into }\zeta).
\end{equation}
The second clause abbreviates a single first-order sentence. In any
subtheory small at $\lambda$ let $I$ be the set of indices of the
first kind of demand present in it. If $\otp(I)\ge\lambda$, its
first $\lambda$ demands give a surjection from the subtheory onto
$\lambda$ by assigning a default value elsewhere. Thus
$\otp(I)<\lambda$. In $V_s$ take $d=I$, $\zeta=\otp(I)$ and the
order isomorphism for $f$. This works even if the whole common part
of the diagram is imposed.

In a model of the full theory, the interpretations of the $c_i$ for
$i<\chi$ are distinct. The required injection therefore gives an
injection from $\chi$ into an ordinal $\zeta<j(\lambda)$.
Consequently $j(\lambda)>\chi>t$. Restrict to $V_t$ as in
Section~\ref{sec:transfer}.

\step{Forcing discontinuity}
Instead, at each stage $\alpha<\kappa$ add
\[
             d\,E\,c_\kappa,\qquad c_i\,E\,d\quad(i<\alpha)
\]
to the common diagram, with $s$ as large as desired above $\kappa$.
Take $d=\alpha$ locally. A model of the union gives, after collapse,
an ordinal bounding $j[\kappa]$ strictly below $j(\kappa)$. This is
$D(\kappa)$.
\end{proof}

The map obtained from \eqref{eq:requests} moves the named ordinal
$\lambda$ above the requested height. Its critical point can be
smaller. We next determine exactly what is lost if one records only
the critical point.

\section{Where the first-failure recursion stops}\label{sec:rec}

Fix one of the two settings throughout this section. Call an ordinal
$d$ a \emph{recurring critical point} if admissible maps with critical
point $d$ exist at unbounded source heights. In the unrestricted case
this is weak extendibility, by restriction. In the other case the
witnesses must retain the fixed data.

\begin{lem}\label{lem:recurs}
If $J(a)$ or $D(\kappa)$ holds, a critical point recurs. Whenever
there is a least recurring critical point $\delta$, it is regular and
uncountable, it is the least chain index for the corresponding logic,
and all sufficiently high admissible maps fix every ordinal below it.
\end{lem}
\begin{proof}
A large image of $a$ requires that some ordinal at most $a$ move.
A discontinuity at $\kappa$ likewise requires a moved ordinal at most
$\kappa$. If none of these possible critical points recurred, their
least bounds on the heights of occurrence would have a common bound,
by Replacement. The same argument bounds simultaneously the
occurrences of points below $\delta$.

The finite ordinals and $\omega$ are fixed. If a smaller ordinal
mapped cofinally into $\delta$, a sufficiently high embedding with
critical point $\delta$ would keep the domain and every value of
that function unchanged. Its image would have to be cofinal in
$j(\delta)>\delta$. This proves both cardinality and regularity.
At each occurrence of $\delta$ we have $\sup j[\delta]=\delta<j(\delta)$.
No smaller discontinuity can occur unboundedly often, so
Theorem~\ref{thm:tests} gives the assertion about the chain index.
\end{proof}

We now have many maps moving $\delta$ but no estimate of the size of
$j(\delta)$. The point of Li's recursion \cite[pp.~3--4]{Li} is to
replace the search for such an estimate by a search for the first
height where an estimate fails. For $a\ge h$ let $F(a)$ be the least
eligible $t>a$ admitting no admissible $i:V_t\to V_v$ with $i(a)\ge t$,
if there is such a $t$. Starting at the fixed $h$, form
\begin{equation}\label{eq:rec}
 s_0=h,\qquad s_{\xi+1}=F(s_\xi),\qquad
 s_\tau=\sup_{\xi<\tau}s_\xi\quad(\tau\text{ a nonzero limit})
\end{equation}
as long as each successor step is defined. The sequence is strictly
increasing. A term with no successor is a success for $J$.

\begin{lem}[Agreement on completed steps]\label{lem:agree}
Suppose $s=(s_\xi:\xi\le\alpha)$ has been formed. All sufficiently
high eligible ranks at limits of limit ordinals compute this segment
correctly. If $j$ is admissible between two such ranks, then
\[
                        j(s)\res(\alpha+1)=s .
\]
In particular $j$ fixes $s_\xi$ whenever it fixes $\xi\le\alpha$.
\end{lem}
\begin{proof}
For each completed successor step and each eligible
$t\in(s_\xi,s_{\xi+1})$, take the least rank of a witness to the
positive test at $t$. These ranks form a set. Take a height above
them, the segment and its parameters, leaving room for the coding
of the rank structures and their satisfaction relations. All those
positive tests hold in each sufficiently high rank under consideration.

At $s_{\xi+1}$ any purported internal witness would be genuine.
Both structures would be full ranks, elementarity is tested by set
satisfaction, and in the case with parameters \eqref{eq:truth} makes
the calculation of eligibility correct even for the proposed target.
Limit suprema are absolute. This proves agreement through $\alpha$.
By elementarity $j(s)$ is the segment computed in the target through
$j(\alpha)\ge\alpha$ with the same defining data. Uniqueness gives
the stated equality.
\end{proof}

The lemma concerns the first failure at each completed step. At a
successful term an initial rank may still find an apparent failure,
because its own supply of possible targets is bounded. We will use
precisely this phenomenon in Corollary~\ref{cor:move}.

\begin{thm}[The two minima]\label{thm:compute}
For either logic of Theorem~\ref{thm:tests}, existence of an ordinary
index, existence of a chain index and existence of a recurring
critical point are equivalent. If $\delta$ is the least recurring
critical point, the first success of \eqref{eq:rec} occurs exactly at
$\delta$. The least ordinary index is $\eta=s_\delta$ and
$\cf(\eta)=\delta$.
\end{thm}
\begin{proof}
By Lemma~\ref{lem:recurs} we can start with the least recurring point
$\delta$. First we show that the recursion has to stop. We then show
that it cannot skip over the least success of $J$.

\step{An upper bound on the number of steps}
If $s_{\delta+1}$ were defined, take a map with critical point
$\delta$ high enough for Lemma~\ref{lem:agree} through $\delta+1$.
For this segment $s$ the image sequence is increasing, so
\[
          j(s_\delta)=j(s)_{j(\delta)}
                    \ge j(s)_{\delta+1}=s_{\delta+1}.
\]
Restriction to $V_{s_{\delta+1}}$ contradicts the failure defining
$s_{\delta+1}$. In particular some ordinal satisfies $J$.

\step{Passing to an initial ordinal}
Suppose $J(a)$ holds and put $\nu=|a|$. Given an eligible $b>\nu$,
choose the source height $t$ above $a,b$, a bijection $\nu\to a$
and the Hartogs ordinal of $b$. With $j(a)\ge t$, the image bijection
gives an injection of that Hartogs ordinal into $j(\nu)$. Thus
$j(\nu)\ge b$. Restriction to $V_b$ proves $J(\nu)$. In particular
the least successful ordinal $\eta$ is a cardinal and is the first
ordinary index by Theorem~\ref{thm:tests}.

\step{No earlier term can reach $\eta$}
Suppose a defined $s_\xi$ with $\xi<\delta$ were at least $\eta$.
Use $J(\eta)$ at a height $t>s_\xi$ sufficiently high for
Lemmas~\ref{lem:recurs} and~\ref{lem:agree} through $\xi$. The map
fixes $\xi$, hence also $s_\xi$. This gives
\[
                        t\le j(\eta)\le j(s_\xi)=s_\xi<t .
\]
All earlier terms are therefore below $\eta$, so none can be
successful. The recursion reaches $\delta$ and continuity gives
$s_\delta\le\eta$. The first step of the proof forces equality.
A shorter cofinal sequence would give, by taking the first term
above each of its entries, a shorter cofinal sequence in the regular
cardinal $\delta$. Hence $\cf(\eta)=\delta$.
\end{proof}

\begin{cor}\label{cor:move}
For each ordinal $b$, all sufficiently high admissible maps of critical
point $\delta$ satisfy $j(\eta)>b$. Consequently $\eta$ is the
supremum of the ordinals fixed by all sufficiently high admissible maps
of critical point $\delta$, where the height bound may depend on the
ordinal.
\end{cor}
\begin{proof}
We may suppose $b>\eta$. For the tests of $J(\eta)$ up to $b$ bound
the least ranks of witnesses as in Lemma~\ref{lem:agree}. Consider the
segment $s$ through $\delta$ and a map of critical point $\delta$
above these bounds and the bound of that lemma. Its image sequence
has a term at $\delta+1$, since $j(\delta)>\delta$. The target
computes $j(s)_\delta=\eta$. Its next term is a failure for $\eta$
in the target, whereas all tests through $b$ succeed there. Thus
\[
                    j(\eta)=j(s)_{j(\delta)}
                            \ge j(s)_{\delta+1}>b .
\]
Restriction to a sufficiently high intermediate height as in
Section~\ref{sec:transfer} gives this conclusion for arbitrary
sufficiently high admissible maps. Now every $s_\xi$ for $\xi<\delta$
is eventually fixed by Lemma~\ref{lem:agree}, and no ordinal
$\ge\eta$ is eventually fixed.
\end{proof}

In the unrestricted case this gives an interpretation of $\eta$ using
only embeddings with one critical point. The companion manuscript
\emph{Critical points, correctness and rank-Berkeley cardinals}~\cite{CP}
compares that ordinal with the corresponding bounds for transitive
targets and for correct ranks. Here the identification follows
directly from the compactness diagram, without any comparison theorem
for more general targets.

\section{Matching vocabularies and quantifier labels}\label{sec:vp}

The main use of the recursion for families is that it lets us pass
from a chain index to a large image for the \emph{test} family. The
logic of interest may have no direct way to express the test.

\proofstart{A}
\begin{proof}[Proof of Theorem~\ref{main:vp}]
Under $\VP[X]$, fix a family with parameter $p$ and choose $n$ as in
Lemma~\ref{lem:transfer}. Lemma~\ref{lem:jump} gives $J(\lambda)$ for
some $\lambda$. Lemma~\ref{lem:recurs} gives $D(\delta)$ for the least
recurring critical point. Applying transfer to the given family
establishes both compactness schemes.

Conversely, fix a definable proper class $\K$ of structures as in
$\VP[X]$. Include its parameters, the vocabulary and a listing of
its symbols in a tuple $p$. For a finite vocabulary a finite listing
suffices. Choose $n$ large enough that membership in $\K$ is absolute
at eligible ranks. Suppose the one family $\Tag(n,p,X)$ has either
kind of index. By Theorems~\ref{thm:tests} and~\ref{thm:compute}
there is $\lambda$ with $J(\lambda)$.

Since $\K$ is proper it contains a structure $A$ of rank at least
$\lambda$. Choose an eligible source $V_t$ well above $A$, and use
$J(\lambda)$ to obtain $j:V_t\to V_u$. Correctness at both ends
gives $j(A)\in\K$, and
\[
                 \rk(j(A))=j(\rk(A))\ge j(\lambda)\ge t>\rk(A).
\]
The listing is fixed, as are all its arguments, so every symbol is
fixed. By the set satisfaction relation for $A$, the restriction of
$j$ to its domain is elementary from $A$ to $j(A)$ in that same
vocabulary. This proves the required instance.

For finite nonempty $X$, $\VP[X]$ is $\VF$. For arbitrary vocabularies
take the set of symbols itself as $X$, using a singleton in the empty
case. The quantifiers used for the converse all have type $(2,1)$.
\end{proof}

A useful further reduction concerns the difference between the rank
and the cardinality of a vocabulary.

\begin{cor}\label{cor:ordinal}
For full $\VP$ it suffices to assume either compactness scheme for
all nonzero ordinal sets of labels, still allowing arbitrary set
parameters.
\end{cor}
\begin{proof}
For the class $\K$ take a nonzero ordinal $\gamma$ above the rank of
its vocabulary and all symbols. Use the same test with $X=\gamma$
and with the vocabulary and the defining parameters in $p$. We need
no listing. Since $j$ fixes all ordinals below $\gamma$, it fixes
$V_\gamma$ pointwise. Indeed, inductively $j(y)$ has the same rank
as $y$ for $y\in V_\gamma$, and all possible members of $j(y)$ have
already been fixed. Restricting to $A$ now gives the embedding as before.
\end{proof}

\subsection{The role of presentations}

One can also formulate the unrestricted result without choosing a
syntax for the quantifiers. The condition below specifies exactly the
amount of control over renamings used in the proof.

\begin{defn}\label{def:presentation}
A definable logic has a \emph{set of presentations} if there is a
set of pairs $(\sigma,\psi)$ of vocabularies and sentences such that
for each $\tau$-sentence $\varphi$ there are a pair in the set and a
symbol injection $f:\sigma\to\tau$ respecting kinds and arities with
\[
             A\models\varphi\quad\Longleftrightarrow\quad
                     f^*A\models\psi
            \qquad\text{for all $\tau$-structures }A.
\]
Here $f^*A$ keeps the domain and interprets $r$ by $f(r)^A$.
The logic has fixed definitions of its syntax and satisfaction with
set parameters.
\end{defn}

\begin{prop}\label{prop:pres}
Full $\VP$ is equivalent to the scheme that every definable logic
with a set of presentations has an ordinary compactness index. The
same holds for a chain index.
\end{prop}
\begin{proof}
Assume $\VP$. Take $X=V_b$ containing the presentation set, all
the symbols of its vocabularies and the defining parameters. Choose
$n$ to reflect syntax, satisfaction and the displayed equivalence in
Definition~\ref{def:presentation}, including the quantification over
structures. Obtain $J(\lambda)$ and $D(\delta)$ as before. In each
transfer proof, up to the last renaming, we get a structure $B$
satisfying $j[T]$. Interpret each old $r$ by $j(r)^B$ to obtain $A$.

Fix one $\varphi\in T$ and one presentation $(\sigma,\psi,f)$.
The pair $(\sigma,\psi)$ is fixed and $j(f)$ presents $j(\varphi)$
by elementarity and correctness. For $r\in\sigma$ we have
$j(f)(r)=j(f(r))$. Therefore
\[
             B\models j(\varphi)
             \ \Longrightarrow\ j(f)^*B=f^*A\models\psi
             \ \Longrightarrow\ A\models\varphi .
\]
This argument is made one sentence at a time. It does not choose
presentations simultaneously. Conversely the tests of
Definition~\ref{def:tag} have a set of presentations obtained by using
all finite standard vocabularies with the original quantifier labels.
Apply Theorem~\ref{main:vp}.
\end{proof}

For example, suppose a logic has a set of sentences on each vocabulary
and respects reducts and renamings. If each sentence has a
well-orderable support of size below a fixed ordinal, rename that
support onto an ordinal below the bound. The resulting standard
vocabularies form a set, and so do all their sentences.
Finite support is a special case. Thus finite support of each
sentence is compatible with the full strength of $\VP$ in this
characterization, even though a finite supply of generalized
quantifiers gives just $\VF$.

\section{Singularity and rank-Berkeley cardinals}\label{sec:rb}

We return to the unrestricted case. The gap between the two minima
provides a fixed bound on the critical sequence. To turn this bound
into self-embeddings of every rank, we will only need to examine a
set of possible failures.

\begin{lem}\label{lem:bounded}
Suppose $\delta$ is a recurring critical point, and some ordinal
$b>\delta$ is fixed by every sufficiently high elementary embedding
between ranks of critical point $\delta$. Then there is a rank-Berkeley
cardinal $r$ with $\delta<r\le b$.
\end{lem}
\begin{proof}
For each uncountable cardinal $\nu\le b$ that is not rank-Berkeley,
record the least $t_\nu>\nu$ for which the set
\[
  \{\crit(i): i:V_{t_\nu}\to V_{t_\nu}\text{ elementary},\
                 i(\nu)=\nu,\ \crit(i)<\nu\}
\]
is bounded in $\nu$. Only maps with a critical point are counted.
By Replacement these heights have a common bound. Choose a witness
$j:V_s\to V_z$ of critical point $\delta$ with $j(b)=b$, high enough
above this bound and $b$ for all the graphs, hierarchies and set
satisfaction relations in the tests. In particular at any recorded
failure the least bad height is computed correctly at both ends.
Every candidate graph at or below that height belongs to both ranks.

Put $d_0=\delta$, $d_{m+1}=j(d_m)$ and $r=\sup_{m<\omega}d_m$.
The sequence is strictly increasing and contained in $b$, since $b$
is fixed. Each $d_m$ is a cardinal by elementarity and absoluteness of
bijections on these bounded ordinals. Thus $r$ is a cardinal. The
sequence is a subset, in graph form, of $\omega\times b$ in the
source, and its image is its shift. Consequently $j(r)=r$.

If $r$ has a recorded failure, the least failing height $t_r$ is
therefore fixed. The restriction $e_0=j\res V_{t_r}$ is an elementary
self-map of $V_{t_r}$ fixing $r$. Its graph belongs to the source by
the height bound. Recursively let $e_{m+1}=j(e_m)$, taking images
of the \emph{graphs}. Every new graph again belongs to the source,
since it is a subset of $V_{t_r}\times V_{t_r}$. By elementarity and
absoluteness, $e_m$ fixes $r$ and has critical point $d_m$. These
critical points are cofinal in $r$, contrary to failure at $t_r$.
\end{proof}

\proofstart{C}
\begin{proof}[Proof of Theorem~\ref{main:indices}]
The existence assertions and cofinality formula follow from
Theorem~\ref{thm:compute} and the restriction characterization of weak
extendibility. If $\delta<\eta$, choose $b=s_\xi>\delta$ with
$\xi<\delta$ using \eqref{eq:rec}. By Lemma~\ref{lem:agree} this
$b<\eta$ is eventually fixed at critical point $\delta$. Hence
Lemma~\ref{lem:bounded} gives a rank-Berkeley cardinal below $\eta$.

Conversely let $\rho$ be the least rank-Berkeley cardinal. At
unboundedly many heights there are self-embeddings with critical point
below $\rho$. Bounding the heights for each possible critical point as
in Lemma~\ref{lem:recurs} gives a recurring point below $\rho$.
It follows that both indices exist and $\delta<\rho$.

The ordinal $\rho$ is computed as the least rank-Berkeley cardinal by
every sufficiently high full rank at a limit of limit ordinals.
Indeed, bound the first bad heights of all smaller candidates as in
Lemma~\ref{lem:bounded}. For $\rho$ itself, at every internal height
the witnessing graphs and the satisfaction tests belong to the
ambient rank. Thus every elementary map between two such high ranks
fixes $\rho$. If $\eta\le\rho$, use $J(\eta)$ at such a height
$t>\rho$ to obtain
\[
                          t\le j(\eta)\le j(\rho)=\rho<t .
\]
This proves $\delta<\rho<\eta$ and completes both directions.
\end{proof}

In particular, when there is no rank-Berkeley cardinal and an index
exists, the least weakly extendible cardinal is extendible. Indeed
$\eta=\delta$, and in applying $J(\eta)$ high enough all smaller
ordinals are fixed by Lemma~\ref{lem:recurs}. Restriction then gives
an embedding of critical point $\delta$ moving it past any prescribed
source height.

\section{How many labels can be fixed?}\label{sec:ber}

Theorem~\ref{main:vp} translates a compactness scheme into a
restriction on vocabularies. To identify a first failure we need the
cost of fixing the \emph{members} of a set. An elementary self-map
fixing an ordinal $\gamma$ may move many ordinals below $\gamma$.
Fixing the labels in the family indexed by $\gamma$ prevents exactly
these moves.

\begin{defn}\label{def:ber}
For a nonempty set $X$ and an uncountable cardinal $\theta$, let
$\Ber_X(\theta)$ assert the following. For each transitive set $M$
with $\theta,X\in M$, each $p\in M$ and each $\xi<\theta$, there is
an elementary $i:M\to M$ such that
\[
  \xi<\crit(i)<\theta,\qquad i(p)=p,\qquad i(X)=X,\qquad
                   i(x)=x\quad(x\in X).
\]
\end{defn}

\begin{thm}\label{thm:ber}
Fix a definable proper class witnessing failure of full $\VP$. For
every nonempty $X$,
\[
                 \VP[X]\quad\Longleftrightarrow\quad
                    \exists\theta\,\Ber_X(\theta).
\]
Every such $\theta$ is Berkeley. The implication from right to left
holds without any failure assumption.
\end{thm}
\begin{proof}
We first extract a bound on critical points. Minimality of that bound
will supply critical points cofinal below it. The converse uses the
index of a rank to distinguish two structures, as in the proof of
\cite[Proposition 5.1]{Moh}.

\step{A uniform bound}
Let $\K$ be the failed class, $q$ its defining parameter and $\tau$
its vocabulary. Assume $\VP[X]$. For an ordinal $b$ write $U(b)$ if,
for every $t>b$ with $X\in V_t$ and every $p\in V_t$, there is an
elementary self-map of $V_t$ with critical point below $b$ fixing
$p,X$ and each $x\in X$.

Take $b$ above the ranks of $q,\tau,X$ and the symbols of $\tau$.
For specified $t,p$ as in $U(b)$, use the tuple
$w=\langle t,p,b,q,\tau\rangle$ and choose $n$ reflecting membership
in $\K$. Lemma~\ref{lem:jump} gives a large-image index $\lambda$
for $n,w,X$. Choose $A\in\K$ of rank at least $\lambda$, and a map
$j$ witnessing $J(\lambda)$ at a height far above $A$ and $t$.
If $\crit(j)\ge b$, rank induction fixes every symbol of $\tau$.
The restriction to $A$ then gives, as in Theorem~\ref{main:vp}, an
elementary embedding into a different member $j(A)$ of $\K$. This
is impossible. Thus $\crit(j)<b$. Since $j(t)=t$, the restriction
to $V_t$ proves $U(b)$.

\step{Minimality}
Let $\theta$ be the least ordinal satisfying $U$. Clearly $U(0)$
fails. For each $\xi<\theta$ pick a single $s>\xi$ and $w\in V_s$
with $X\in V_s$ witnessing failure of $U(\xi)$. Given also a
transitive $M$ containing $\theta,X$ and $p\in M$, use $U(\theta)$
in a much higher rank with the single parameter
$\langle s,w,\xi,M,p\rangle$. Its critical point cannot be below
$\xi$, by restriction to $V_s$, and cannot equal $\xi$, which was
fixed. It therefore belongs to $(\xi,\theta)$. By taking the rank
high above $\theta$ these points are actual uncountable cardinals,
using the cofinal map argument of Lemma~\ref{lem:recurs}. This proves
that $\theta$ is an uncountable cardinal. Restriction to $M$ keeps
the critical point because $\theta\in M$ and $M$ is transitive.
Thus $\Ber_X(\theta)$ holds.

Whenever $\Ber_X(\theta)$ holds and $N$ is transitive with
$\theta\in N$, use a high rank containing $N,X,\theta$ as $M$ and
fix $N$ as parameter. Restriction to $N$ proves that $\theta$ is
Berkeley even if $X\notin N$.

\step{Recovering two different structures}
Assume $\Ber_X(\theta)$ and let $\mathcal A$ be a proper class as in
$\VP[X]$. Choose $b$ so that the set of ranks attained by members
of $S=\mathcal A\cap V_b$ has order type at least $\theta$.
This uses the first $\theta$ occupied ranks, with no choice of
representatives. Let $g$ be their increasing enumeration, of length
$\theta$. In a sufficiently high rank obtain a self-embedding $i$
fixing the tuple consisting of $S,g$, the vocabulary and a listing
of its symbols. The map also fixes the labels pointwise and hence
every symbol. Put $d=\crit(i)<\theta$. Choose one $A\in S$ of rank
$g(d)$. Then $i(A)\in S$ and
\[
                   \rk(i(A))=g(i(d))>g(d).
\]
Here $i(d)<\theta$ since $\theta=\dom(g)$ is fixed. Restriction to
the domain of $A$ yields the desired elementary embedding.
\end{proof}

\proofstart{B}
\begin{proof}[Proof of Theorem~\ref{main:threshold}]
For any nonzero ordinal $\gamma$, $\Ber_\gamma(\theta)$ forces
$\theta>\gamma$, since every ordinal below $\gamma$ is fixed.
Conversely, if $\theta$ is Berkeley and $\theta>\gamma$, take a
self-embedding at a high rank fixing a given $M,p$ as a pair and
having critical point above both $\gamma$ and the requested lower
bound. This uses \cite[Lemma 4.2]{Moh}. Restriction to $M$ gives
$\Ber_\gamma(\theta)$. Hence, under the fixed failure of $\VP$,
Theorems~\ref{main:vp} and~\ref{thm:ber} give
\begin{equation}\label{eq:threshold}
        \Qc[\gamma]\quad\Longleftrightarrow\quad
        \text{there is a Berkeley cardinal greater than }\gamma .
\end{equation}
The same holds for $\Qch[\gamma]$.

Since $\VF$ holds, $\gamma=1$ gives at least one Berkeley cardinal.
They are bounded, by Corollary~\ref{cor:ordinal} or directly by the
rank of the failed vocabulary. Their supremum $\Theta$ is Berkeley.
Indeed, if it is not attained, a transitive set containing $\Theta$
contains every smaller candidate. Given $\xi<\Theta$, use one of
these cardinals strictly above $\xi$. This supplies the required
critical point below $\Theta$. Thus $\Theta$ is the largest Berkeley
cardinal. This is the label version of Mohammd's threshold for
ranks of vocabularies \cite[Theorem 5.2 and Corollary 5.3]{Moh}.

For clarity, one can exhibit a \emph{single} failing family.
In the uniform bound argument of Theorem~\ref{thm:ber}, set
$X=\Theta$ and fix $n$ and $b$ from the failed instance as there.
If every test $\Tag(n,w,\Theta)$ for the tuples $w$ in that argument
had at least one kind of index, Theorems~\ref{thm:tests}
and~\ref{thm:compute} would give $U(b)$ and hence a Berkeley cardinal
greater than $\Theta$. So one of these tests has neither index.
Each nonempty restriction to $Y\subseteq\Theta$ of cardinality
$<\Theta$ can be relabelled by an ordinal below $\Theta$, with the
relabeling included as a parameter. By \eqref{eq:threshold} each
has an ordinary index. For this fixed family the least such indices
form a set by Replacement. Any infinite cardinal bounding this set
works for every one of the restrictions, by monotonicity of ordinary
compactness.
\end{proof}

\begin{cor}\label{cor:equicon}
Over $\ZF$ the scheme of ordinary compactness somewhere for every
finite definable family, with a failure for some uniformly definable
set-indexed family, is equiconsistent with the existence of a Berkeley
cardinal. The same holds for chain compactness. In either separation
the least ordinary index of $\LL^2$ is singular.
\end{cor}
\begin{proof}
Theorem~\ref{main:vp} identifies either separation with $\VF$ and a
failure of $\VP$. By renaming, finite vocabularies give precisely the
scheme for types in $V_\omega$. Apply \cite[Theorem 5.13]{Moh} with
the same convention on schemes. In the separation itself,
Theorem~\ref{main:threshold} gives a Berkeley cardinal and the
parameter lemma makes it rank-Berkeley. Now use
Theorem~\ref{main:indices}.
\end{proof}

\section{A varying syntax and two further questions}\label{sec:final}

\subsection{The diagonal test}

There is a way to make the large image in
\eqref{eq:requests} a large image of the critical point itself.
It changes the logic with the ordinal tested. Write
$\LL^2_{\kappa\omega}$ for full second-order logic with finite
quantification, finitely many free variables per formula and
well-founded Boolean combinations indexed by well-orderable sets of
size $<\kappa$. This convention also makes sense at a singular
$\kappa$. The following comparison uses the familiar diagram for
extendibility \cite{Mag,DKO}. We give the argument to specify its use
of well-orderability.

\begin{prop}\label{prop:diag}
For each infinite cardinal $\kappa$,
\[
              \Co_\kappa(\LL^2_{\kappa\omega})
              \quad\Longleftrightarrow\quad
              \kappa\text{ is extendible}.
\]
\end{prop}
\begin{proof}
Use the unrestricted diagram of Theorem~\ref{thm:tests} with
$\lambda=\kappa$, including \eqref{eq:requests}. For each $\xi<\kappa$
add the sentence
\[
          \forall v\,\left(v\,E\,c_\xi\ \longleftrightarrow\
                         \bigvee_{\zeta<\xi}v=c_\zeta\right),
\]
with falsity for the empty disjunction. All the sentences hold at
the source, so the construction of the local models is unchanged.
In the collapsed target they give $j(\xi)=\xi$ by induction below
$\kappa$. Now $j(\kappa)$ exceeds the prescribed height, so the
critical point is $\kappa$. Restriction gives extendibility.

Conversely, take an extendibility embedding at a sufficiently high
source as in Lemma~\ref{lem:transfer}, above the full syntax trees
of the theory and the least ranks of the local models. At this
height the tests of well-foundedness and the satisfaction calculations
for these set trees are absolute. For example, well-foundedness can
be tested on all subsets of the nodes, and a satisfaction relation
is a subset of the set of nodes paired with assignments. These
sets are present in the full ranks. The same applies in the target.
The proof of transfer gives a model of $j[T]$. At a Boolean node
with immediate subformulas $Y$, choose an enumeration of this one
set of length $\xi<\kappa$. Its image has the same domain and range
$j[Y]$, so $j(Y)=j[Y]$. The empty case is immediate. This supplies
the Boolean step in the well-founded induction for the reduct.
No family of enumerations is required.
\end{proof}

The distinction explains a difficulty with the first theories in
\cite[Corollaries 4.7 and 4.9]{DKO}, in version 1. Under the
definition of compactness there, even $\VF$ implies ordinary
compactness somewhere for the fixed logic $\LL^2$. Indeed apply
Lemma~\ref{lem:jump} with a singleton label set and then restrict
from sufficiently high correct ranks to obtain the unrestricted
$J$ of Theorem~\ref{thm:tests}. As Li \cite[p.~4]{Li} observes in
connection with \cite[Proposition 4.2]{DKO}, the diagram gives no
corresponding bound on the image of a smaller recurring critical
point. The predecessor sentences in Proposition~\ref{prop:diag}
supply exactly the missing constraint.

\begin{cor}
The following theories are equiconsistent.
\begin{enumerate}
\item $\ZF+\VP+\forall\kappa\,\neg\Co_\kappa(\LL^2_{\kappa\omega})$,
where $\kappa$ ranges over infinite cardinals.
\item $\ZF$ together with the existence of unboundedly many rank-Berkeley cardinals.
\end{enumerate}
\end{cor}
\begin{proof}
Apply Proposition~\ref{prop:diag} to (i) and (iv) of
\cite[Corollary 6.8]{Moh}. In the first theory the fixed finitary
logic still has an ordinary compactness index.
\end{proof}

\subsection{What the tests leave undecided}

For an arbitrary fixed family, the parameter-preserving embeddings
used to prove compactness may fix more than its semantics requires.
For example, adding a redundant label can impose an extra fixed
object on the corresponding diagram even when the new quantifier
can be eliminated from every formula. The calculation of minima in
Theorem~\ref{thm:compute} uses the ability of the logic itself to
recover precisely the permitted maps.

\begin{ques}
For a uniformly definable family of generalized quantifiers with both
indices, under what semantic conditions does the first chain index
equal the cofinality of the first ordinary index? Can equality fail
for an extension by a single quantifier of finite relational type?
\end{ques}

For arbitrary sets of labels, Theorem~\ref{thm:ber} gives an embedding
criterion. Some elementary size comparisons already go in opposite
directions. Under the hypotheses of Theorem~\ref{main:threshold},
any nonempty $X$ of rank below $\Theta$ satisfies $\Qc[X]$, by taking
a critical point above its rank in the proof of that theorem. If
$X$ maps onto $\Theta$, a listing by $\Theta$ can be pulled back to
$X$, so $\VP[X]$ and hence $\Qc[X]$ fail. Even without a surjection,
an injection $\Theta\to\mathcal P(X)$ obstructs $\Ber_X(\theta)$ for
every possible $\theta\le\Theta$. Indeed, fix the injection as a
parameter in a high rank. Every subset of $X$ is fixed, by membership
on the fixed elements of $X$. Injectivity would then force every
ordinal below $\Theta$ to be fixed.

\begin{ques}
Assume $\VF$ and a failure of $\VP$, and let $\Theta$ be the largest
Berkeley cardinal. If no injection $\Theta\to\mathcal P(X)$ exists,
must $\Qc[X]$ hold for a nonempty set $X$?
\end{ques}

\end{document}